\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,hmargin=1in,vmargin=0.82in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Diff}{\mathrm{Diff}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Bun}{\mathrm{Bun}}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\title{Flat three-sphere bundles over bases of small simplicial volume}
\author{Nuutti Kuosa\\[-0.2em]
 {\small \href{https://orcid.org/0009-0003-4770-6289}{ORCID 0009-0003-4770-6289}}}
\date{}
\hypersetup{
 pdftitle={Flat three-sphere bundles over bases of small simplicial volume},
 pdfauthor={Nuutti Kuosa}
}

\begin{document}
\maketitle
\vspace{-0.8em}

\begin{abstract}
Every oriented smooth \(S^3\)-bundle over a closed connected oriented
smooth \(4\)-manifold is bordant to a smoothly flat bundle whose base
has arbitrarily small simplicial volume. This answers a smooth form
of Question~3.13 in the problem list of Nariman and Yazdi. Two
bundles over \(\CP^2\) associated to the circle actions of weights
\((1,1)\) and \((1,2)\) give an integral basis of \(H_4(B\SO(4);\Z)\)
and hence a smooth flat representative in every oriented bundle
bordism class. In dimensions at least four, the infimum of
simplicial volume in a bordism class of maps to a connected CW
complex equals the \(\ell^1\)-seminorm of the image of the fundamental
class. We use this equality and the Monod--Nariman vanishing theorem
for fourth bounded cohomology to obtain the volume bound.
\end{abstract}

\section{Introduction}

An oriented smooth \(S^3\)-bundle is smoothly flat if it admits
locally constant transition functions in
\(\Diff_+(S^3)\), or equivalently is induced by a representation of
the fundamental group of its base in that group. We consider bordism
over oriented bases. Two bundles are bordant if they are the boundary
restrictions, with the appropriate orientations of the bases, of a
smooth oriented \(S^3\)-bundle over a compact oriented bordism.

Question~3.13 of Nariman and Yazdi \cite{NY} asks whether flattening
an \(S^3\)-bundle over a \(4\)-manifold up to bordism allows a bound on
the simplicial volume of the new base independent of the original
bundle. The question is phrased for \(C^0\)-flat bundles with nonzero
Euler and first Pontryagin classes. It asks for a bound in ordinary
bundle bordism. The construction below gives a bound as small as
prescribed for oriented smooth \(S^3\)-bundles in the stated dimension,
with no restriction on the characteristic classes.

\begin{theorem}\label{thm:main}
Let \(B\) be a closed connected oriented smooth \(4\)-manifold and
let \(E\to B\) be an oriented smooth \(S^3\)-bundle. For every
\(\varepsilon>0\), there is a closed connected oriented smooth
\(4\)-manifold \(B'\) and a smoothly flat \(S^3\)-bundle \(E'\to B'\)
bordant to \(E\to B\) through oriented smooth \(S^3\)-bundles, with
\[
  \|B'\|<\varepsilon.
\]
\end{theorem}

The bordism preserves the Euler and first Pontryagin numbers of the
bundle and the signature of the base. A semi-\(s\)-cobordism in
Freedman's sense \cite{Freedman} gives a degree-one map \(B'\to B\),
which would force \(\|B'\|\ge\|B\|\). Question~3.12 of \cite{NY}
asks for a flat pullback of a generalized Hopf bundle along a
degree-one map from an integral homology sphere to \(S^4\).

Nariman's free-action constructions already give rational
surjectivity in degree four \cite[Theorems~1.7--1.8]{NarimanSphere}.
Prigge proved rational characteristic class injectivity in all
degrees \cite[Corollary~1.6]{Prigge}. Here an action with a stabilizer
of order two supplies the missing integral test. For the volume
estimate, we adapt normed realization to a fixed bordism class
\cite[Theorem~3.1]{CL}, \cite[Theorem~8.1]{HL}, \cite[Proposition~5.1]{LP}.

\section{Integral smooth flat representatives}

Set \(G=\Diff_+(S^3)\), equipped with its smooth topology, and let
\(\eta\colon BG^\delta\to BG\) be the comparison from the discrete
group. By Hatcher's theorem \cite{Hatcher}, \(G=\Diff_0(S^3)\)
and the linear action induces a homotopy equivalence
\(B\SO(4)\to BG\). We use \(e,p_1\) for the corresponding integral
characteristic classes on \(BG\).

\begin{proposition}\label{prop:surj}
The map \(\eta\) is surjective on \(H_4(-;\Z)\) and on
\(\Omega^{\SO}_4(-)\).
\end{proposition}

\begin{proof}
Write \(\nu\colon B\Gamma^+_3\to B\mathrm{GL}^+_3(\R)\) for the
normal bundle map of the oriented smooth Haefliger groupoid,
and \(\gamma_3\) for the tautological bundle on the target.
The equivariant Mather--Thurston theorem
\cite[Theorem~2.2 and Corollary~2.4]{NarimanSphere} factors \(\eta\),
up to homotopy, through
\[
 BG^\delta\xrightarrow{\ \beta\ }
 \Bun(TS^3,\nu^*\gamma_3)//G\xrightarrow{\ p\ }BG,
\]
where \(//\) denotes the Borel construction, \(\Bun\) is the space
of oriented fiberwise linear isomorphisms covering maps to
\(B\Gamma^+_3\), and \(\beta\) is an integral homology equivalence.
The space \(\Bun(TS^3,\nu^*\gamma_3)\) is connected. Its section-space
model has \(3\)-connected fibers by Haefliger's connectivity theorem
\cite[Section~2 of the preprint]{NarimanSurvey}, so relative
obstruction theory over \(S^3\times I\) joins any two sections.
A Haefliger structure on an \(S^3\)-bundle with normal bundle
identified with its vertical tangent bundle lifts the classifying
map to this Borel construction. Indeed, if \(\Phi\) is the
classifying bundle map of the structure, a fiber parametrization
\(\varphi\colon S^3\to E_u\) determines the element
\(\Phi\circ D\varphi\) of \(\Bun\). This assignment is continuous
by adjunction on \(TS^3\), and replacing \(\varphi\) by \(\varphi g\)
precomposes its value by \(Dg\). It therefore gives a section of
the associated \(\Bun\)-bundle, which is the pullback of \(p\).

Let \(L\) be a complex line bundle over \(\CP^2\) with
\(c_1(L)=x\) and \(\langle x^2,[\CP^2]\rangle=1\).
For positive integers \(a,b\), the sphere bundle of
\(L^{\otimes a}\oplus L^{\otimes b}\) is associated to the unit circle
bundle of \(L\) by the action
\[
 t\cdot(z_1,z_2)=(t^az_1,t^bz_2).
\]
Its infinitesimal generator \(X\) never vanishes. In a local bundle
chart \(U\times S^3\), the distribution \(TU\oplus\R X\) is integrable.
On overlaps, the transition function is rotation by a circle element
depending on the base point. Its derivative sends vertical \(X\) to
\(X\) and adds only multiples of \(X\) to the base directions. Thus
the distributions glue to a codimension-two foliation. If \(N\) is
its normal bundle, the projection from the vertical tangent bundle
onto \(N\) has kernel \(\R X\). Orient \(N\) by the vertical
orientation with \(X\) first. The field \(X\) and a splitting
identify the vertical tangent bundle with \(\R\oplus N\).
Stabilize the transverse charts and transition
germs by a trivial real line. Explicitly, a transverse chart \(f_i\)
becomes \((0,f_i)\) and a transition germ \(h_{ij}\) becomes
\(\mathrm{id}_{\R}\times h_{ij}\). The product preserves the cocycle
identities. It is continuous on the germ data because on a local
section of the germ groupoid it is the product change of coordinates
restricted to the zero slice of the added line. The stabilized data
give a codimension-three Haefliger structure with the required normal
bundle. Frobenius charts exist at exceptional orbits as well,
since \(X\) is nowhere zero and the foliation has constant rank.

Consequently the classifying images of \([\CP^2]_{\Z}\) for
\((a,b)=(1,1),(1,2)\) lift to \(H_4(BG^\delta;\Z)\).
The characteristic numbers on the \((a,b)\) bundle are
\((ab,a^2+b^2)\), since both classes come from the underlying
oriented real \(4\)-plane bundle. The two rows \((1,2)\) and
\((2,5)\) have determinant \(1\).
The free Hopf and anti-Hopf actions give \((1,2)\) and \((-1,2)\),
which span the index-four sublattice \(p_1[B]\equiv2e[B]\pmod4\).
The weight \((1,2)\) test has \(p_1[B]-2e[B]=1\).

For completeness, \(H_4(B\SO(4);\Z)\) is free of rank two.
Its rational rank is two. The mod-two cohomology in degree four
has basis \(w_2^2,w_4\). At each odd prime the spin cover induces an
isomorphism in cohomology with field coefficients and
\(\mathrm{Spin}(4)\cong S^3\times S^3\). Thus the degree-four
homology has dimension two with coefficients in each prime field,
and the universal coefficient theorem rules out torsion in the
finitely generated integral group. Evaluation on \(e,p_1\) sends the
two test classes to a basis of \(\Z^2\). The evaluation map is thus
surjective between free groups of rank two, so the test classes
form an integral basis.

For a path-connected CW complex \(Y\), oriented bordism in degree
four fits into the split exact sequence
\[
 0\longrightarrow\Omega^{\SO}_4(\mathrm{pt})
 \longrightarrow\Omega^{\SO}_4(Y)
 \xrightarrow{\ [M,f]\mapsto f_*[M]_{\Z}\ }H_4(Y;\Z)
 \longrightarrow 0.
\]
The Atiyah--Hirzebruch spectral sequence gives this sequence since
\(\Omega^{\SO}_i(\mathrm{pt})=0\) for \(1\le i\le3\). The term
\(H_0(Y;\Omega^{\SO}_4(\mathrm{pt}))\) survives by the retraction
to a point, which also gives the splitting. Apply the sequence to
the comparison \(\eta\), using CW models. The map on the point
summand is the identity, so its surjectivity in integral homology
implies its surjectivity in oriented bordism.
\end{proof}

\section{Simplicial volume in a bordism class of maps}

For a class \(\alpha\) in real singular homology, write
\(\|\alpha\|_1\) for the infimum of the \(\ell^1\)-norms of its
real singular cycle representatives. The simplicial volume
\(\|M\|\) of a closed oriented \(M\) is \(\|[M]_{\R}\|_1\).

\begin{proposition}\label{prop:seminorm}
Let \(Y\) be a path-connected CW complex, \(n\ge4\), and
\(f\colon M\to Y\) a map from a closed connected oriented smooth
\(n\)-manifold. Then
\[
 \inf_{[N,g]=[M,f]}\|N\|=\|f_*[M]_{\R}\|_1,
\]
where the infimum is over closed connected oriented smooth
\(n\)-manifolds \(N\) and maps \(g\colon N\to Y\) in the given
oriented bordism class over \(Y\).
\end{proposition}

\begin{proof}
Functoriality gives the lower bound. Let \(\varepsilon>0\) and
choose a real singular cycle \(z\) representing \(f_*[M]_{\R}\)
with \(\|z\|_1<\|f_*[M]_{\R}\|_1+\varepsilon\). Choose a fundamental
cycle \(u\) of \(M\) and a real chain \(v\) in \(Y\) with
\(\partial v=f_\#u-z\). The image of \(f\) and the images of the
finitely many simplices of \(z\) and \(v\) lie in a finite
subcomplex \(K\subseteq Y\), since a compact subset of a CW complex
is contained in a finite subcomplex. We may enlarge \(K\) by finitely
many paths and their supporting subcomplexes so that it is connected.
Then \(f\) factors as \(M\xrightarrow{f_K}K\hookrightarrow Y\) and
\((f_K)_*[M]_{\R}\) is represented by \(z\) in \(K\).

There is an oriented bordism over \(K\) from \(f_K\) to a map
\(g_K\colon N\to K\) inducing an isomorphism on fundamental groups.
Starting from \(M\times I\), homotope the map on an outgoing collar
to be constant on a small ball. Attach \(1\)-handles with feet in
that ball and map their cores to loops generating \(\pi_1(K)\),
so the map is surjective on \(\pi_1\). Its kernel is then finitely normally
generated, because both groups are finitely presented. Represent
normal generators by disjoint embedded circles in the outgoing boundary.
Their normal bundles are oriented and trivial. Homotope the map
near each circle to factor through projection onto the circle,
then attach framed \(2\)-handles and extend the map using the chosen
nullhomotopies in \(K\). The dual handles have indices \(n-1\)
and \(n\), both at least three.
Consequently the final connected boundary has the fundamental
group of the trace, and its map to \(K\) induces the desired
isomorphism.

By the \(\ell^1\)-mapping theorem \cite[Corollary~3.5]{HL}, a
map inducing an isomorphism on fundamental groups preserves the
\(\ell^1\)-seminorm. Therefore
\[
 \|N\|
 =\|(g_K)_*[N]_{\R}\|_1
 =\|(f_K)_*[M]_{\R}\|_1
 \le\|z\|_1.
\]
The bordism over \(K\) gives the required bordism over \(Y\) after
composition with the inclusion. The choice of \(K\) can depend on
the cycle and on \(\varepsilon\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use Proposition~\ref{prop:surj} to lift the oriented bordism class
of the initial bundle to \(\Omega^{\SO}_4(BG^\delta)\).
Choose a connected representative \(f\colon M\to BG^\delta\)
by joining components with \(1\)-handles over \(BG^\delta\) if needed.
For the zero class use a constantly mapped \(S^4=\partial D^5\).
The map \(f\) classifies a smoothly flat bundle over \(M\).
Monod and Nariman
\cite[Theorem~1.8]{MN} show that
\(H_b^4(\Diff^r_0(S^3)^\delta;\R)=0\) for every positive integer
\(r\ne4\) and for \(r=\infty\). Thus \(H_b^4(BG^\delta;\R)=0\)
by the classifying-space description of group bounded cohomology
\cite[Theorem~3.1]{HL}.
The duality of bounded cohomology with the \(\ell^1\)-seminorm
\cite[Proposition~3.4]{HL} gives \(\|f_*[M]_{\R}\|_1=0\).
Proposition~\ref{prop:seminorm} yields a representative on \(B'\)
with \(\|B'\|<\varepsilon\). The second bordism is over
\(BG^\delta\) and carries a smoothly flat bundle. For the first
bordism, Hatcher's theorem gives a reduction to a real \(4\)-plane
bundle, which may be taken smooth. The boundary identifications
can be smoothed \cite{MW}. Using collars, glue the smooth bundles
along \(M\).
\end{proof}

\begin{remark}
The two test bundles and the trivial bundle over \(\CP^2\) also
show that the three integers consisting of the Euler number, the
first Pontryagin number, and the base signature can be prescribed
independently for smoothly flat \(S^3\)-bundles over bases with
\(\|B'\|<\varepsilon\). For the zero triple, use the trivial flat
bundle over \(S^4\), which has zero simplicial volume. Otherwise
take the signed bordism sum of the three bundles, join its base
components by \(1\)-handles over \(BG\), and apply Theorem~\ref{thm:main}.
\end{remark}

\begin{remark}
Over a smooth base, the topological Smale theorem
\cite[Section~1.3]{MN} identifies a topological sphere bundle with
structure group \(\mathrm{Homeo}_0(S^3)\) with the sphere bundle of a
smooth oriented real \(4\)-plane bundle. Theorem~\ref{thm:main}
then gives a bordism through topological sphere bundles with that
structure group to a smoothly flat bundle. A \(C^0\)-flat
representative also follows directly from the topological
Mather--Thurston homology equivalence \cite[Section~6 of the preprint]{NarimanSurvey}
and fourth bounded cohomology vanishing \cite[Theorem~1.8]{MN}.
\end{remark}

\end{document}